\documentclass[12pt,letterpaper]{article}
\usepackage{amsmath,amssymb,mathtools,amsthm}
\usepackage[top=2cm,bottom=2cm,left=2.5cm,right=2cm]{geometry}
\usepackage{enumitem,etoolbox}
\usepackage[T1]{fontenc}
\usepackage{xcolor}
\usepackage[affil-it]{authblk}
\usepackage[colorlinks=true,allcolors=blue]{hyperref}
\hypersetup{pdftitle={The complexity of detecting local sources and approximating replicator attractors},pdfauthor={Ruixue Yuan and Zhenyu Sun}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\cont}{cont}
\DeclareMathOperator{\Int}{int}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\A}{\mathcal A}
\newcommand{\avg}[1]{\langle #1\rangle}
\newcommand{\eps}{\varepsilon}
\newcommand{\NP}{\mathrm{NP}}
\newcommand{\coNP}{\mathrm{coNP}}
\newcommand{\clique}{\textsc{Clique}}
\allowdisplaybreaks[2]
\title{The complexity of detecting local sources\\ and approximating replicator attractors}
\author{Ruixue Yuan and Zhenyu Sun}
\date{}

\begin{document}
\maketitle
\vspace{-1.35em}
\begin{abstract}
A sink of the preference graph of a finite game determines a union of faces in the mixed strategy space. How hard is it to detect an obstruction to attraction under the replicator flow? In bimatrix games, deciding whether a sink has a local source is NP-complete even with strict payoffs and just one pure profile outside the sink.

We also construct strict seven-player games with no local source and a unique minimal attractor. For each~$n$ the preference graph is fixed and the action counts are $n,n,2,2,2,2,2$. The Hausdorff distance from the attractor to the union of faces is either zero or at least~$1/(1024n^2)$ in the maximum norm. Approximating this distance to absolute error~$1/(4096n^2)$ is NP-hard. The first reduction recovers a clique of the target size from last visits to probability superlevel sets. In the second, such a clique gives a periodic orbit on which two gains are positive on average but never positive together.
\end{abstract}
\begingroup
\makeatletter
\patchcmd{\l@section}{1.0em}{0.42em}{}{}
\makeatother
\small\setlength{\baselineskip}{12.2pt}
\setcounter{tocdepth}{1}
\tableofcontents
\endgroup

\section{Introduction}

Consider a nonempty set of pure profiles joined by paths of weakly improving unilateral moves in both directions. If no such move leaves the set, it forms a sink of the preference graph. The mixed profiles that assign probability one to this sink form a union of faces called its content. The replicator flow preserves the content. Does it attract nearby trajectories uniformly?

A \emph{local source} is a stationary point in the content that belongs to a subgame extending outside it, with every unused action in that subgame strictly profitable. Such a point witnesses instability. Even for a strict bimatrix game with just one corner outside the sink, deciding whether this witness exists is~$\NP$-complete (Theorem~\ref{hard:main}).

In the absence of local sources, how far can a unique minimal attractor extend beyond the content? With seven players and a fixed preference graph at each size, deciding whether this distance vanishes is~$\coNP$-hard. An estimate to within~$1/(4096n^2)$ decides whether an $n$-vertex graph has a clique of a prescribed size (Theorem~\ref{sev:hard}).

\paragraph{Attraction and finite tests.}
In strict four-by-four games attraction can change at a heteroclinic threshold while the preference graph stays fixed and local sources remain absent~\cite[Theorem~1.1]{YuanSunThreshold}. Linear programming can test for weighted contraction in bimatrix games~\cite[Corollary~3.4]{YuanSunCertificates}. More generally, minimal attractors coincide with isolated sink chain components~\cite[Theorem~2.3 and Corollary~2.4]{YuanSunMergers}. In two-row games and strict three-by-three games, absence of a local source exactly characterizes attraction of the content~\cite[Theorems~2.1 and~4.1]{YuanSunSmall}. If both payoff matrices have rank at most one after removing row and column effects, failure of attraction is equivalent to the existence of a four-cell obstruction~\cite[Theorem~1.1]{YuanSunLowRank}.

Deciding minimal attraction of a given content is~$\Sigma^0_3$-complete even in a fixed binary-action game with one varying rational parameter~\cite[Theorem~1.3]{YuanSunArithmetic}. In another fixed-size family of binary-action games, the integer parameters for which the unique minimal attractor has positive entropy form a~$\Sigma^0_1$-complete set~\cite[Theorem~1.3]{YuanSunEntropy}. Attraction itself is undecidable in strict bimatrix games with just one missing corner~\cite[Theorems~1.3 and~9.1]{YuanSunBimatrix}. Here we ask about the cost of a finite witness and the precision needed to distinguish two possible attractor geometries.

Biggar and Shames~\cite[Theorem~5.2]{BS} place the content of a sink in a single chain component. Biggar and Papadimitriou~\cite[Section~4]{BP} ask how to test attraction of the content and which points one must add when attraction fails. When the minimal attractor is unique and contains the content, we ask how far its most distant point lies from the content.

\paragraph{The two reductions.}
We use the $\NP$-complete problem \clique{}~\cite{Karp}. The computational input lists all payoffs as binary-encoded rationals. Reductions for decision problems are polynomial-time many-one reductions. The approximation lower bound uses one call to an algorithm returning a rational estimate. The preference graph can be supplied with the input, since enumerating all unilateral switches takes polynomial time in the table size.

In Section~\ref{hard:sec} a clique of the target size supports a local source. Conversely, we track cumulative frequencies on any orbit outside the content that stays near it for all backward time. Comparing the last times at which two rows reach a fixed probability threshold rules out large cumulative mass on two nonadjacent vertices. In Sections~\ref{sev:main} and~\ref{sec:five} two binary players respond to a periodic orbit of three others. They can gain at different times, and the period controls their average gains. Section~\ref{sec:seven} adds two players whose stationary mixtures encode a clique of the target size. Choosing the response rate inversely proportional to the period gives an explicit distance bound.

\subsection{Games and attracting sets}

Consider a finite set of players, each with a nonempty finite action set~$A_i$. The pure profiles form~$A=\prod_i A_i$, and the mixed profiles form~$X=\prod_i\Delta(A_i)$. Extend each payoff~$u_i$ by independent mixing. The replicator flow~$\varphi_t$ on~$X$ solves
\begin{equation*}
 \dot z_{ia}=z_{ia}\bigl(u_i(a,z_{-i})-u_i(z)\bigr)\,.
\end{equation*}
The payoff differences are bounded, so a positive coordinate stays positive for every finite time, forward or backward. Each product face and its relative interior are invariant. Neighborhoods and interiors are relative to the state space under discussion.

A unilateral switch gives an arc of the \emph{preference graph} if the switching player's payoff weakly increases. A game is \emph{strict} if each player has pairwise distinct payoffs against every pure profile of the other players. A \emph{sink} is a strongly connected component with no outgoing arc. For a sink~$H$ write
\begin{equation*}
 K=\cont(H)=\Bigl\{z\in X:\prod_i\supp z_i\subseteq H\Bigr\}\,.
\end{equation*}
This \emph{content} is the union of the product faces with all vertices in~$H$. It is the zero set of the probability $\sum_{a\notin H}\prod_i z_{i,a_i}$ of a pure outcome outside~$H$.

\begin{definition}
A nonempty compact invariant set~$D$ is \emph{attracting} if it has a neighborhood~$U$ such that $\sup_{z\in U}\dist(\varphi_tz,D)\to0$ as $t\to\infty$. A \emph{minimal attractor} is an attracting set with no proper attracting subset. We allow~$D=X$.
\end{definition}

Uniform attraction implies Lyapunov stability. For a prescribed neighborhood, uniform attraction keeps all sufficiently late images inside it, and continuity on the remaining compact time interval suffices after shrinking the initial neighborhood.

\begin{definition}
A \emph{local source} for~$H$ is a point of~$K$ that is a quasi-strict Nash equilibrium of the negated game on a product face~$Y$ containing the point with $Y\not\subseteq K$~\cite[Definition~2.1]{BP}. In the original game each player's actions in use have equal payoff, and every unused action available to that player in~$Y$ pays strictly more.
\end{definition}

\subsection{Backward orbits and faces}

To prove attraction of~$K$, we will exhibit a neighborhood in which no point outside~$K$ can spend its entire past.

\begin{lemma}[Backward criterion]\label{pre:back}
A nonempty compact invariant set~$D$ is attracting if and only if some compact neighborhood~$B$ of~$D$ satisfies
\begin{equation*}
 \{z:\varphi_{-t}z\in B\text{ for every }t\ge0\}=D\,.
\end{equation*}
If the backward limit set of~$z$ meets an attracting set~$D$, then~$z\in D$.
\end{lemma}
\begin{proof}
Take~$B$ inside a neighborhood of uniform attraction. If $\varphi_{-t}z\in B$ even along a sequence of times tending to infinity, applying the corresponding forward maps gives $\dist(z,D)=0$. Invariance gives the reverse inclusion.

Conversely, suppose the displayed equality holds. If points tending to~$D$ leave~$\Int B$, their first exit times tend to infinity by continuity and invariance. Any limit of the exit points lies on the boundary of~$B$ and has its entire past in~$B$, a contradiction. Thus the future of some neighborhood of~$D$ stays in~$B$. If convergence there were nonuniform, we could take endpoints a fixed positive distance from~$D$ at times tending to infinity. A convergent subsequence would again give a point outside~$D$ with its entire past in~$B$.
\end{proof}

\begin{lemma}[Vertices and faces]\label{pre:face}
Every attracting set contains the content of some sink. If it contains one vertex of a sink~$H$, it contains~$\cont(H)$. Hence an attracting content is a minimal attractor.
\end{lemma}
\begin{proof}
We give a volume argument for the face property of~\cite[Lemma~2.2]{YuanSunMergers}. On a face~$E$ meeting an attracting set~$D$, the intersection $D\cap E$ attracts a relative neighborhood uniformly. Indeed, points in~$E$ approaching~$D$ approach~$D\cap E$ by compactness. Every sufficiently small closed neighborhood~$N$ of the intersection in~$E$ therefore satisfies $\varphi_T(N)\subset\Int_E N$ for large~$T$.

In the relative interior of~$E$, choose a reference action~$b_i$ for each player and use the coordinates $\log(z_{ia}/z_{ib_i})$ for the other available actions. Each velocity is a payoff difference independent of that player's coordinates. The divergence vanishes, so the flow preserves Lebesgue volume in these coordinates. In positive dimension a nonempty compact set in this chart cannot map into its interior under any time map. The compact image would leave a nonempty open part of the interior uncovered, contradicting volume preservation.

Choose a face of least dimension meeting~$D$. Its intersection with~$D$ lies in the relative interior, so we can take~$N$ there. The volume argument forces dimension zero. From any such vertex, membership in~$D$ propagates along each strict improvement edge by Lemma~\ref{pre:back}, since every interior point of the edge tends backward to its initial vertex and closedness adds the terminal vertex. On a tie edge all points are fixed, so the intersection with~$D$ is both open and closed in the edge. Thus~$D$ contains a sink and every vertex of each sink it meets.

Finally consider a face~$E$ all of whose vertices belong to~$D$. By induction on dimension its boundary in its affine hull belongs to~$D$. If some point were missing, choose~$N$ as above omitting it. Then $C=E\setminus\Int_E N$ is nonempty and compact in the relative interior of~$E$, and $\varphi_{-T}(C)\subseteq E\setminus N\subseteq\Int_E C$. This contradicts volume preservation in reverse time. Thus~$E\subseteq D$. Any attracting subset of~$\cont(H)$ contains a vertex, necessarily in~$H$, and hence the whole content.
\end{proof}

\section{Detecting local sources in bimatrix games}\label{hard:sec}

With prescribed supports and a fixed subgame, the local source conditions are linear. Choosing the supports is the hard part. A clique of the target size supplies them in our construction. Conversely, a point outside the content whose entire past stays sufficiently close to it forces such a clique.

\begin{theorem}\label{hard:main}
Given a rational bimatrix game and a sink~$H$, deciding whether~$H$ has a local source is~$\NP$-complete. Deciding whether~$\cont(H)$ is attracting is~$\coNP$-hard. Both results hold for strict games in which~$H$ consists of all pure profiles except one.
\end{theorem}

\subsection{A certificate and its dynamical consequence}

For membership in~$\NP$, guess the two nonempty supports and the two sets of actions available in the subgame. Check that the supports are contained in the respective action sets, their product lies in~$H$, and the product of the available sets extends outside~$H$. Require zero probabilities off the supports and normalization for each player. Against the opponent's mixture, compare each available action with one reference action in the support. Require equality on the support and a payoff advantage of at least~$\sigma$ for each unused available action. Require also that every support probability be at least~$\sigma$, with $0\le\sigma\le1$.

These rational linear constraints have polynomial encoding length. Reject an infeasible system. Otherwise maximize~$\sigma$ on the resulting compact polytope. A positive optimum is equivalent to a local source with these choices. An optimal vertex has polynomial bit length by Cramer's rule after clearing denominators, so the probabilities and the positive slack give a polynomially verifiable certificate.

\ifdim\dimexpr\pagegoal-\pagetotal\relax<4\baselineskip\newpage\fi
\begin{lemma}\label{local:escape}
In any finite game, a local source for~$H$ makes~$\cont(H)$ Lyapunov unstable.
\end{lemma}
\begin{proof}
We use the local source argument of~\cite[Lemma~2.2]{BP} in the form of~\cite[Lemma~1.2]{YuanSunSmall}. Let~$z$ be the source in~$Y$. Eliminate one support coordinate per player and extend the polynomial vector field to the affine hull of~$Y$. At the equilibrium~$z$ the forward linearization has the form
\begin{equation*}
 \begin{pmatrix} M & P \\ 0 & D \end{pmatrix},
\end{equation*}
where~$D$ is diagonal with the strictly positive growth rates of the unused actions in~$Y$. Every generalized eigenspace with nonpositive real part projects to zero in those coordinates. The unstable subspace thus projects onto their entire coordinate space.

The local strong unstable manifold is tangent to this subspace, even in the presence of center directions~\cite[Theorem~9.4]{Teschl}. Take a curve on it through~$z$ with derivative equal to one in each unused coordinate. On its positive side near~$z$ the support coordinates remain positive as well. Any such point lies in the relative interior of~$Y$, hence outside~$\cont(H)$, and tends backward to~$z$. Points arbitrarily near the content can therefore reach a fixed positive distance from it.
\end{proof}

\subsection{One missing corner}

Start with a simple undirected graph and a target clique size between two and its number of vertices. Add a universal vertex and increase the target by one. A clique of the new size contains at least the old target number of original vertices, and the universal vertex extends any original clique. Write~$G$ for the enlarged graph, $[n]=\{1,\ldots,n\}$ for its vertices, $1$ for the new vertex and~$k$ for the new target. Let~$N_{ij}=1$ for distinct nonadjacent vertices and~$N_{ij}=0$ otherwise. Set
\begin{equation*}
 \eta=\frac1{100n^2},\quad \delta=\frac{\eta}{4n},\quad
 a=\frac1k-\delta,\quad b=\frac1k+\delta,\quad
 L=\frac1\eta,\quad \tau=\frac{\delta}{4},\quad \rho_i=\frac{\tau i}{n}\,.
\end{equation*}
Each player has the actions $[n]\cup\{*\}$. To study backward orbits we specify the matrices~$R,S$ for reversed time. The input game has payoffs~$(-R,-S)$. For $i,j\in[n]$ set
\begin{equation*}
\begin{aligned}
 R_{ij}&=\mathbf 1_{i=j}-a+\rho_i, & S_{ij}&=b-\mathbf 1_{i=j}-LN_{ij}+\rho_j,\\
 R_{i*}&=-1+\rho_i, & S_{*j}&=-1+\rho_j,\\
 R_{*j}&=R_{**}=0, & S_{i*}&=S_{**}=0\,.
\end{aligned}
\tag{2.1}\label{2.1}
\end{equation*}
Each entry has $O(\log n)$ bits. Since $\tau<a<b$, $b+\tau<1$ and $L>2$, the offsets break all unilateral ties and preserve all strict comparisons.

In the input game every unilateral switch away from~$(*,*)$ is profitable. In column~$j$ we have $-R_{jj}<0=-R_{*j}<-R_{ij}$ for each ordinary row~$i\ne j$. When $i\sim j$ in~$G$ we also have $-S_{ij}<0=-S_{i*}<-S_{ii}$. In particular the path
\begin{equation*}
 (j,j)\longrightarrow(*,j)\longrightarrow(i,j)
 \longrightarrow(i,*)\longrightarrow(i,i)
\end{equation*}
joins the diagonal cells for the edge~$\{i,j\}$. Exchanging~$i,j$ gives a return path. These paths visit every cell with exactly one star and every off-diagonal cell corresponding to an edge. For a nonedge~$i,j$ one can go from~$(j,j)$ to~$(i,j)$ and then to~$(1,j)$, since $\rho_1<\rho_i$ and $j\ne1$. Thus the unique sink~$H$ omits just~$(*,*)$. With row and column mixtures~$x,y$, put $p=x_*$ and $q=y_*$. Then $K=\{pq=0\}$.

If~$D$ is a clique of size~$k$, let $\bar\rho=k^{-1}\sum_{i\in D}\rho_i$. Give both players support~$D$ and take
\begin{equation*}
 x_i=\frac1k+\rho_i-\bar\rho,\qquad y_i=\frac1k+\bar\rho-\rho_i
 \qquad(i\in D)\,.
\end{equation*}
The coordinates are positive and sum to one on each side. Against~$y$, row~$i\in D$ earns $y_i-a+\rho_i=\delta+\bar\rho$ in~$R$. Against~$x$, column~$i\in D$ earns $b-x_i+\rho_i=\delta+\bar\rho$ in~$S$. The star earns zero for either player. This gives a local source on the face allowing $D\cup\{*\}$ to each player, so Lemma~\ref{local:escape} rules out attraction.

\subsection{Recovering a clique from a backward orbit}

Suppose a point outside~$K$ has its entire past in the compact neighborhood $\{pq\le1/4\}$. From here to the end of the section, $t\ge0$ denotes backward time, so play follows~$(R,S)$ and $p,q>0$. Write
\begin{equation*}
 (X_i,Y_i,P,Q)(t)=\int_0^t (x_i,y_i,p,q)(s)\,ds\,.
\end{equation*}
Our aim is to show that the rows with large cumulative mass~$X_i(t)$ form a clique carrying nearly all the mass. The difficulty is that two such rows may attain appreciable probabilities at quite different times.

\emph{Total time on the stars.}
The diagonal terms in the two mean payoffs cancel. Since both stars earn zero, putting $\Delta=b-a+2\tau=5\delta/2$ gives
\begin{align*}
 (\log pq)'={}&-(b-a)(1-p)(1-q)+L\sum_{i,j}x_iN_{ij}y_j\\
 &+p(1-q)+q(1-p)-\sum_i\rho_i x_i-\sum_j\rho_j y_j\\
 \ge{}&-\Delta+\tfrac12(p+q)\,.
\end{align*}
Indeed $2pq\le\sqrt{pq}(p+q)\le(p+q)/2$. Integration and $\log(pq)\le0$ give
\begin{equation*}
 \min\{\log p(t),\log q(t)\}\ge-\Delta t-O(1),\qquad
 P(t)+Q(t)\le2\Delta t+O(1)\,.
 \tag{2.2}\label{2.2}
\end{equation*}
The constants in~$O(1)$ may depend on the game and the orbit, but are uniform in time and over the finitely many applicable indices.

\emph{When a row is active.}
For each initially positive ordinary action, integrate the equation for its log probability ratio to the corresponding star. The payoff differences in~\eqref{2.1} give
\setcounter{equation}{2}
\begin{align}
 \log\frac{x_i(t)}{p(t)}
 &=\log\frac{x_i(0)}{p(0)}+Y_i(t)-at-(1-a)Q(t)+\rho_i t\,,\label{hard:x}\\
 \log\frac{y_i(t)}{q(t)}
 &=\log\frac{y_i(0)}{q(0)}+bt-X_i(t)-L\sum_j N_{ji}X_j(t)\notag\\
 &\hspace{2em}-(1+b)P(t)+\rho_i t\,.\label{hard:y}
\end{align}
For a row with $x_i(0)>0$, the left side of~\eqref{hard:x} is at most $\Delta t+O(1)$ by~\eqref{2.2}. Whenever $x_i(t)\ge\eta$, it is at least~$\log\eta$. Using the bounds on~$Q$ we obtain, with $B'=a+3\Delta$,
\begin{equation*}
 Y_i(t)\le B't+O(1),\qquad
 x_i(t)\ge\eta\ \Longrightarrow\ Y_i(t)\ge(a-\tau)t-O(1)\,.
 \tag{2.5}\label{2.5}
\end{equation*}

These two estimates force the matching column to have been active recently. Take $\lambda=4\eta$ and put
\begin{equation*}
 r=B'\lambda-3\Delta-\tau\ge \frac{4\eta}{n}-\frac{31\delta}{4}>0\,,
\end{equation*}
where $B'\ge1/k\ge1/n$ and $\eta=4n\delta$. Subtracting the upper bound at~$(1-\lambda)t$ from the lower bound at~$t$ in~\eqref{2.5}, we find that $x_i(t)\ge\eta$ implies
\begin{equation*}
 \int_{(1-\lambda)t}^t y_i(s)\,ds\ge rt-O(1)\,.
\end{equation*}
For all sufficiently large such~$t$ there is an $s$ in this interval with $y_i(s)\ge r/(2\lambda)$. In particular column~$i$ is present. At time~$s$ the left side of~\eqref{hard:y} is bounded below, so
\begin{equation*}
 X_i(s)+L\sum_j N_{ji}X_j(s)\le(b+\tau)s+O(1)\,.
\end{equation*}
Each cumulative mass grows by at most~$\lambda t$ from~$s$ to~$t$. Enlarging the constants to cover bounded times gives, whenever $x_i(t)\ge\eta$,
\begin{equation*}
\begin{aligned}
 X_i(t)&\le(b+\tau+\lambda)t+O(1)\,,\\
 X_j(t)&\le\bigl((b+\tau)/L+\lambda\bigr)t+O(1)
     &&\text{if } N_{ji}=1\,.
\end{aligned}
\tag{2.6}\label{2.6}
\end{equation*}

\emph{Last visits.}
Fix~$T$ and let~$t_i$ be the last time in~$[0,T]$ with $x_i(t_i)\ge\eta$, when such a time exists. Afterwards row~$i$ gains at most~$\eta T$ in cumulative mass. If there is no such time, $X_i(T)\le\eta T$. Thus~\eqref{2.6} gives for every~$i$
\begin{equation*}
 X_i(T)\le(b+\tau+5\eta)T+O(1)\,.
\end{equation*}
For nonadjacent distinct~$i,j$ with both times defined, suppose $t_i\ge t_j$. Apply the second bound in~\eqref{2.6} at~$t_i$. For $t_i<t\le T$ we have $x_j(t)<\eta$, so
\begin{equation*}
 X_j(T)\le\bigl((b+\tau)/L+5\eta\bigr)T+O(1)\le6\eta T+O(1)\,.
\end{equation*}
It follows that $\{i:X_i(T)>7\eta T\}$ is a clique for every sufficiently large~$T$. If no clique has size~$k$, then $\sum_i X_i(T)=T-P(T)$ and~\eqref{2.2} imply
\begin{equation*}
 1-2\Delta\le\liminf_{T\to\infty}\frac{\sum_i X_i(T)}{T}
 \le (k-1)(b+\tau+5\eta)+7n\eta<1-2\Delta\,.
\end{equation*}
For the strict inequality, the excess over $(k-1)/k$ plus~$2\Delta$ is at most
\begin{equation*}
 n(\delta+\tau+12\eta)+2\Delta
 =\frac{12+5/(16n)+5/(4n^2)}{100n}<\frac1n\le\frac1k\,.
\end{equation*}
This contradiction requires no convergence of empirical frequencies.

\begin{proof}[Proof of Theorem~\ref{hard:main}]
In the absence of a clique of size~$k$, no point outside~$K$ has its entire past in $\{pq\le1/4\}$. Lemmas~\ref{pre:back} and~\ref{pre:face} make~$K$ a minimal attractor, so Lemma~\ref{local:escape} excludes local sources. A clique of size~$k$ gives a local source and hence instability. Thus~\eqref{2.1} reduces \clique{} to local source existence and its complement to attraction in polynomial time. Together with the certificate above this proves both claims.
\end{proof}

On the family~\eqref{2.1}, the content is attracting exactly when there is no local source. The certificate for a local source does not give an~$\NP$ upper bound for failure of attraction in general.

\section{Two additional binary players}\label{sev:main}

Two players can benefit from entering at different times along the same periodic orbit. Their average gains can both be positive even if the gains are never positive together. To see how this can enlarge a minimal attractor in the absence of local sources, we first identify the attractor.

\subsection{The trapping region}

Let~$\psi_t$ be the replicator flow of a finite game with state~$b$. Add two binary players whose choices leave all base payoffs unchanged. Write~$x,y$ for their respective probabilities of action~$1$. For multi-affine functions $h,k$ of the base with $-1<h,k<1$ everywhere and a constant $\gamma>0$, set
\begin{equation}\label{sev:pair}
\begin{aligned}
 \dot x&=\gamma x(1-x)\bigl[(1-y)h(b)-y\bigr]\,,\\
 \dot y&=\gamma y(1-y)\bigl[(1-x)k(b)-x\bigr]\,.
\end{aligned}
\end{equation}
For all binary players below we take the payoff to action~$0$ to be zero. The factor multiplying the product of the two action probabilities is the payoff to action~$1$. We call the square of possible~$(x,y)$ at a fixed base state its fiber.

Write~$H$ for all pure profiles except the layer $x=y=1$. Throughout this section assume that~$H$ is the unique sink. Its content is $K=\{(b,x,y):xy=0\}$. We verify the graph assumption separately for each application.

\begin{lemma}\label{sev:trap}
For the full flow~$\varphi_t$, put $B=\{xy\le1/2\}$. There is a unique minimal attractor, given by
\begin{equation*}
 \A=\bigcap_{t\ge0}\varphi_t(B)
 =\overline{\{z:\dist(\varphi_{-s}z,K)\to0\text{ as }s\to\infty\}}\,.
\end{equation*}
Its basin of attraction is $\{xy<1\}$.
\end{lemma}
\begin{proof}
For $V=xy$, direct differentiation gives
\begin{equation}\label{sev:V}
 \dot V=\gamma V\bigl[(1-x)(1-y)(h+k)-x(1-y)-y(1-x)\bigr]\,.
\end{equation}
When $1/2\le V<1$ the bracket is at most
\begin{equation*}
 2-3(x+y)+4V\le 2-6\sqrt V+4V=2(1-\sqrt V)(1-2\sqrt V)<0\,.
\end{equation*}
Thus~$B$ maps into its interior at every positive time. Every orbit starting with $V<1$ enters this interior in finite time, since the bound is strictly negative on the compact interval from~$1/2$ to any initial value in~$[1/2,1)$. The nested compact images of~$B$ approach their invariant intersection~$\A$ uniformly in distance. It contains~$K$ by invariance, and the layer $V=1$ is invariant and disjoint from~$B$. This proves attraction and the basin formula.

To prove minimality, we adapt the comparison of backward orbits in~\cite[Lemma~4.1]{YuanSunEntropy}. If $x=1$ and $y>0$, then~$y\to1$ backward, so the past cannot lie in~$B$. Likewise if $y=1$ and $x>0$. Thus $z\in\A\setminus K$ has $0<x,y<1$. Set
\begin{equation*}
 X=\log\frac{x}{1-x},\qquad Y=\log\frac{y}{1-y},\qquad
 \ell(a)=\frac{1}{1+e^{-a}}\,.
\end{equation*}
In backward time~$s$ write $h_s=h(\psi_{-s}b)$ and $k_s=k(\psi_{-s}b)$. We have
\begin{equation}\label{sev:rev}
 X'=\gamma[-h_s+(1+h_s)\ell(Y)]\,,\qquad
 Y'=\gamma[-k_s+(1+k_s)\ell(X)]\,.
\end{equation}

Keep the same base and decrease both initial log ratios by~$\delta>0$, obtaining a point~$z_\delta$. Denote its backward solution by a subscript~$\delta$. As long as the two log-ratio differences are positive, their derivatives
\begin{equation*}
 (X-X_\delta)'=\gamma(1+h_s)(y-y_\delta),\qquad
 (Y-Y_\delta)'=\gamma(1+k_s)(x-x_\delta)
\end{equation*}
are positive as well. Both differences therefore remain at least~$\delta$.

Suppose $x_\delta y_\delta$ fails to tend to zero. Both perturbed probabilities then exceed a fixed~$\eps>0$ at arbitrarily large times. The original probabilities are then in $[\eps,1-\kappa]$ for some fixed~$\kappa>0$, by compactness of~$\A$ and the exclusions on its boundary. At these times both log-ratio differences are bounded above, while both probability differences are at least~$\delta\eps\kappa$ by the mean value theorem for~$\ell$. Probability velocities have magnitude at most~$\gamma/4$. Hence on infinitely many disjoint intervals of a common positive length both probability differences retain at least half this lower bound. Since $1+h$ and $1+k$ have positive minima on the compact base, both log-ratio differences must diverge. This contradicts the upper bounds at the chosen times.

It follows that~$z_\delta$ approaches~$K$ backward. Every attracting set contains~$K$ by Lemma~\ref{pre:face} and uniqueness of the sink. By Lemma~\ref{pre:back} it also contains the closure in the statement. This applies to~$\A$ itself. Conversely each point of~$\A\setminus K$ is a limit of the points~$z_\delta$ as $\delta\downarrow0$. The equality follows, and~$\A$ lies in every attracting set.
\end{proof}

\subsection{Two gains on one orbit}

At~$x=y=0$ the gains from entering are $\gamma h$ and~$\gamma k$. We compare their backward averages at the same base point. Write $\avg{f}$ for a period average, with the constant value at an equilibrium.

\begin{lemma}\label{sev:average}
Fix an initial base state~$b$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,itemsep=2pt]
\item If some~$f\in\{h,k\}$ satisfies
\begin{equation*}
 \limsup_{S\to\infty}\frac1S\int_0^S f(\psi_{-s}b)\,ds<0\,,
\end{equation*}
then~$\A$ meets this fiber exactly in its two coordinate axes.
\item Suppose~$b$ lies on a periodic orbit or is stationary. If $\avg h,\avg k>0$, then~$\A$ contains a point of this fiber with $xy>0$. Moreover~$K$ is Lyapunov unstable and no neighborhood of~$K$ is attracted to~$K$ even pointwise.
\end{enumerate}
\end{lemma}
\begin{proof}
In (i), suppose the negative upper average is that of~$h$. At an interior point of the square, $X'\ge-\gamma h_s$ in~\eqref{sev:rev} gives $X\to+\infty$. Then $Y'=\gamma[1-(1+k_s)(1-x)]\to\gamma$, so $xy\to1$ in backward time. Hence the point lies outside~$\A$. The boundary cases follow from the proof of Lemma~\ref{sev:trap}. If the negative upper average is that of~$k$, start with~$Y$.

In (ii), let~$T$ be a period and put $\mu=\min\{\avg h,\avg k\}$. Take any $T>0$ at an equilibrium. Since $|X'|,|Y'|\le\gamma$ and $\ell(a+r)\le e^r\ell(a)$ for $r\ge0$, initial probabilities in $(0,\mu e^{-\gamma T}/4)$ stay below~$\mu/4$ throughout the first backward period. Integrating~\eqref{sev:rev} shows that each log ratio decreases by at least~$\gamma\mu T/2$ over the period. The argument repeats, and both probabilities tend backward to zero. The initial point belongs to~$\A$ by Lemma~\ref{sev:trap}. Since forward images of points arbitrarily close to~$K$ reach this same point outside~$K$, stability fails.

To see why pointwise attraction also fails, consider the forward time-$T$ map of the fiber. At~$(1,0)$ the two multipliers are $e^{-\gamma T\avg h}$ and $e^{-\gamma T}$. At~$(0,1)$ they are $e^{-\gamma T}$ and $e^{-\gamma T\avg k}$. Both corners are sinks of the map, while the origin is a source with multipliers $e^{\gamma T\avg h},e^{\gamma T\avg k}$. These formulas follow by linearizing~\eqref{sev:pair} at the corners, where the off-diagonal derivatives vanish.

For $0<a<1$ the two points $(a,0)$ and $(0,a)$ tend to the respective sinks, since the log odds of the positive coordinate increase by a fixed amount each period. Their joining segment must contain an interior point outside both disjoint open basins. If its iterates approached the axes, their limit set would lie on the axes. Any nonzero point of that set would force it to contain a sink by forward invariance and closedness, so the orbit would enter that sink's basin. The only other possibility is convergence to the origin, impossible for an interior point at a hyperbolic source. Such segments exist arbitrarily close to~$K$.
\end{proof}

\begin{remark}[Excluding local sources]\label{sev:local}
If~$h,k$ are nowhere simultaneously nonnegative, then~$H$ has no local source. Any face extending outside~$K$ must allow action~$1$ to both new players. At $x=y=0$ a source requires $h,k>0$. At $0<x<1$ and $y=0$ it requires $h=0$ and $(1-x)k-x>0$. Both cases violate the hypothesis. At $x=1$ and $y=0$ the second player's gain is~$-\gamma$. Exchanging the players covers the other axis.
\end{remark}

\section{A threshold with five binary players}\label{sec:five}

We need two gains that are positive on average along one orbit but never positive together. Three binary players supply such an orbit. With~$u,v,w$ denoting the probabilities of action~$1$, their equations are
\begin{equation}\label{sev:gate}
 \dot u=u(1-u)(2v-1),\quad
 \dot v=v(1-v)(1-2u),\quad
 \dot w=w(1-w)(2v-1)\,.
\end{equation}
The pure~$(u,v)$ profiles form a directed four-cycle. By choosing~$v$ we can switch~$w$ in either direction, so the base graph is strongly connected. The equation for~$w$ makes $w=u$ invariant. On that set the multi-affine term~$uw$ acts as~$u^2$.

\begin{lemma}\label{sev:clock}
Every noncentral interior orbit of~$(u,v)$ is periodic, with $\avg u=\avg v=1/2$. Every $T>4\pi$ occurs as a least period. On an orbit of least period~$T$,
\begin{equation*}
 \avg{u^2}=\avg{(1-u)^2}\ge\frac12-\frac{\pi}{T}\,.
\end{equation*}
\end{lemma}
\begin{proof}
Differentiation gives the first integral $L=u(1-u)v(1-v)$. For $0<L<1/16$ its level consists of the two branches
\begin{equation*}
 2v-1=\pm\sqrt{1-4L/[u(1-u)]}
\end{equation*}
joined at the roots~$u_-<u_+$ of $u(1-u)=4L$. This is a smooth closed curve without equilibria. Integrating the two log-ratio equations over one circuit gives both means.

Since $u(1-u)-4L=(u-u_-)(u_+-u)$, integration along the branches and the substitution $u=(1+\sqrt{1-16L}\cos\theta)/2$ give
\begin{equation*}
 T=2\int_{u_-}^{u_+}
 \frac{du}{\sqrt{u(1-u)}\sqrt{(u-u_-)(u_+-u)}}
 =4\int_0^\pi\frac{d\theta}{\sqrt{1-(1-16L)\cos^2\theta}}\,.
\end{equation*}
The period depends continuously on~$L$ in this interval. It tends to~$4\pi$ as $L\uparrow1/16$ and diverges as $L\downarrow0$ by monotone convergence. On the other hand,
\begin{equation*}
 \int_0^T u(1-u)\,dt
 =2\int_{u_-}^{u_+}\frac{\sqrt{u(1-u)}\,du}{\sqrt{(u-u_-)(u_+-u)}}
 \le\int_0^\pi d\theta=\pi\,.
\end{equation*}
Subtracting the mean of~$u(1-u)$ from that of~$u$ or~$1-u$ proves the estimate.
\end{proof}

\begin{theorem}\label{sev:five}
Combine~\eqref{sev:gate} and~\eqref{sev:pair} with $\gamma>0$ and
\begin{equation*}
 h=uw-c,\qquad k=(1-u)(1-w)-c,\qquad 1/4<c<1\,.
\end{equation*}
All these games have the same strict preference graph. The unique sink~$H$ consists of all pure profiles except those with $x=y=1$, and it has no local source. The unique minimal attractor satisfies
\begin{equation*}
 \A=\cont(H)\quad\Longleftrightarrow\quad c\ge1/2\,.
\end{equation*}
\end{theorem}
\begin{proof}
In the layer $x=y=0$, entry by the first added player is profitable precisely at pure base profiles with $u=w=1$, and entry by the second precisely at $u=w=0$. In either layer with one entrant, the base can move to a profile where that player prefers to leave. When one has entered, the other strictly prefers to stay out. The base can move freely within each layer. Thus the three layers in~$H$ communicate, no arc leaves~$H$, and the excluded layer has exits. All comparisons are strict and independent of~$c,\gamma$ in the indicated ranges.

By Cauchy--Schwarz,
\begin{equation}\label{root:bound}
 \sqrt{uw}+\sqrt{(1-u)(1-w)}\le1\,.
\end{equation}
If both gains were nonnegative at $x=y=0$, the left side would be at least $2\sqrt c>1$. Remark~\ref{sev:local} excludes local sources and Lemma~\ref{sev:trap} gives uniqueness of~$\A$.

For $c\ge1/2$ we have $h+k\le-u(1-w)-w(1-u)\le0$. Thus~\eqref{sev:V} gives $\dot V<0$ for $0<V<1$, including at the threshold parameter. If~$V$ had a positive maximum on~$\A\subseteq B$, running backward from a maximizer would increase it, contrary to invariance. Hence $\A=K$.

For $c<1/2$ take $w=u$ and an orbit of least period~$T$ large enough that $1/2-\pi/T>c$. Lemma~\ref{sev:clock} gives positive means for both gains. By Lemma~\ref{sev:average}(ii), $\A$ contains points off the axes.
\end{proof}

\section{Approximating the distance in seven-player games}\label{sec:seven}

We measure distance in the maximum norm on all action probabilities, including both coordinates of every binary player. Let~$d_{\mathrm H}$ be the induced Hausdorff distance. In the setting of Section~\ref{sev:main}, every point of~$K$ has $x=0$ or $y=0$. The distance from~$(b,x,y)$ to~$K$ is therefore at least~$\min\{x,y\}$. Setting the smaller probability to zero and its complement to one attains this bound. Since $K\subseteq\A$, we obtain
\begin{equation}\label{haus}
 d_{\mathrm H}(\A,K)=\max_{z\in\A}\dist(z,K)=\max_{(b,x,y)\in\A}\min\{x,y\}\,.
\end{equation}
The approximation problem asks for a rational number within a given absolute error of this scalar.

\begin{theorem}\label{sev:hard}
For seven players with action counts $n,n,2,2,2,2,2$, deciding whether the content of a given sink is a minimal attractor is~$\coNP$-hard. There is a family of strict games with the same preference graph for each fixed~$n$, a unique sink~$H$, no local source for~$H$ and a unique minimal attractor~$\A$, on which it is~$\NP$-hard to distinguish
\begin{equation*}
 \A=\cont(H)\qquad\text{from}\qquad
 d_{\mathrm H}(\A,\cont(H))\ge\frac1{1024n^2}
\end{equation*}
with the positive-distance case as the yes case. Consequently approximating this distance to absolute error $1/(4096n^2)$ is~$\NP$-hard on the same family.
\end{theorem}

\subsection{The payoff table}

Let~$M$ be the adjacency matrix of a simple undirected graph on~$[n]$ and let $2\le m\le n$ be the clique target. A uniform distribution on a clique of size~$m$ gives the quadratic form~$p^{\mathsf T}Mp$ the value $1-1/m$. We put a threshold midway between this value and the corresponding value for size~$m-1$. Set
\begin{equation*}
 c=1-\frac1{2(m-1)}-\frac1{2m},\qquad
 \eps=\frac1{2n},\qquad \eta=\frac1{100n^3},\qquad
 \gamma=\frac1{128n^2}\,.
\end{equation*}

Keep the three binary players in~\eqref{sev:gate}. Add to the base two players with mixed strategies~$p,q$ on~$[n]$. Their respective payoffs for actions~$i,j$ are
\begin{equation}\label{sev:coord}
 r(u)(q_i+\eta i/n),\qquad r(u)(p_j+\eta j/n),\qquad r(u)=1-3u/2\,.
\end{equation}
The last two players follow~\eqref{sev:pair} with
\begin{equation}\label{sev:hardhg}
 h=\frac{p^{\mathsf T}Mq-c}{8}+uw-\frac12,\qquad
 k=\frac{p^{\mathsf T}q-\eps}{8}+(1-u)(1-w)-\frac12\,.
\end{equation}
The first gain tests adjacency across the two mixtures. The second tests whether they put enough weight on matching actions. Every payoff is multi-affine in the opponents' strategies. Evaluating at pure profiles gives an explicit rational table with $32n^2$ rows and $O(\log n)$ bits per entry.

\emph{Pure comparisons.}
Against a fixed pure action the matching bonus in~\eqref{sev:coord} exceeds all offset differences, and the offsets separate all unmatched actions. Changing~$u$ from zero to one changes the common factor from~$1$ to~$-1/2$, reversing every comparison. With the two pure labels fixed, the first three players can reach any pure state of their subgame. Thus we can set~$u$ to allow any desired switch by the player using~$p$, reset it for the one using~$q$, and finally restore the three binary actions. This makes the five-player base strongly connected.

At pure base profiles the signs of~$h,k$ are exactly those in Theorem~\ref{sev:five}, since the terms divided by eight have magnitude at most~$1/8$. Hence the strict preference graph depends only on~$n$ and its unique sink~$H$ consists of the $24n^2$ profiles with $xy=0$. On the entire mixed space we have $|h|,|k|\le5/8$. Simultaneous nonnegativity would require both $uw\ge3/8$ and $(1-u)(1-w)\ge3/8$, contradicting~\eqref{root:bound}. Remark~\ref{sev:local} and Lemma~\ref{sev:trap} give absence of local sources and uniqueness of the minimal attractor.

\subsection{When the two mixtures agree}

The clique bound concerns a single probability vector, whereas~\eqref{sev:hardhg} uses two. We show that along the relevant backward orbits either the matching term is too small or the two vectors agree at every limit point.

With~$r=1$ in~\eqref{sev:coord}, denote the autonomous two-player flow by~$\Phi_\tau$. Define
\begin{equation*}
 d=p^{\mathsf T}q,\qquad F=d+\frac{\eta}{n}\sum_{i=1}^n i(p_i+q_i)\,.
\end{equation*}
The partial derivatives of~$F$ are the pure action payoffs. Substitution of the replicator equations gives
\begin{equation*}
 \frac{dF}{d\tau}
 =\operatorname{Var}_{i\sim p}(q_i+\eta i/n)
  +\operatorname{Var}_{j\sim q}(p_j+\eta j/n)\,.
\end{equation*}
The derivative vanishes exactly at stationary points. Each forward or backward limit set of~$\Phi$ consists of stationary points, since it is invariant and the bounded monotone function~$F$ is constant there.

At any stationary point, indifference on the support of~$p$ gives
\begin{equation*}
 p_i>0\quad\Longrightarrow\quad
 q_i=d+\frac{\eta}{n}\Bigl(\sum_j j p_j-i\Bigr)\,.
\end{equation*}
If $d>\eta$, this implies $\supp p\subseteq\supp q$. Interchanging the players gives equality. On the common support~$S$, indifference and normalization now give
\begin{equation}\label{sev:support}
 p_i=q_i=\frac1{|S|}+\frac{\eta}{n}
 \left(\frac1{|S|}\sum_{j\in S}j-i\right)\qquad(i\in S)\,.
\end{equation}
Thus $d=\sum_i p_i^2\ge1/n$. In this case $F\ge1/n$, whereas $d\le\eta$ implies $F\le3\eta<1/n$. A single limit value of~$F$ cannot accommodate both cases.

In backward time~$s$ the actual pair is $\Phi_{\tau(s)}(p(0),q(0))$ with
\begin{equation*}
 \tau(s)=-\int_0^s r(u(-a))\,da\,.
\end{equation*}
This follows by the chain rule even where~$r$ changes sign. For $(u,v)$ in the open square, the mean of~$u$ is~$1/2$ at the center and on every periodic orbit. Hence $\tau(s)=-s/4+O(1)$ along each such orbit. All backward limit points of the pair belong to the same backward limit set of~$\Phi$. Either $d\le\eta$ at all of them or $p=q$ at all of them.

\subsection{The distance gap}

\emph{No clique of size~$m$.}
The Motzkin--Straus bound~\cite[Theorem~1]{MS} gives, for any probability vector~$p$,
\begin{equation*}
 p^{\mathsf T}Mp\le1-\frac1{m-1}\,.
\end{equation*}
Here the adjacency form counts each edge twice. To see the bound, fix the total mass of any two nonadjacent vertices in the support. The form is affine in the split of this mass, so moving all of it to one endpoint need not decrease the value. Iteration leaves a clique support, on which the form is $1-\sum_i p_i^2$ and the support has size at most~$m-1$.

We check Lemma~\ref{sev:average}(i) at every base point. On the boundary of the~$(u,v)$ square the backward orbit tends to a vertex, since the flow on each open edge has constant direction. If $u\to0$, then $\limsup h_s\le-3/8$ by~\eqref{sev:hardhg}. If $u\to1$, the same bound holds for~$k_s$.

In the open square, $uw\le u$ and $(1-u)(1-w)\le1-u$, so both products have backward upper average at most~$1/2$. A continuous function on the compact space of pairs~$(p,q)$ has limsup along the backward orbit bounded by its maximum on the backward limit set. If $d\le\eta$ throughout that set, the upper average of~$k_s$ is at most $(\eta-\eps)/8<0$. Otherwise $p=q$ throughout the limit set. The clique bound then makes the upper average of~$h_s$ at most
\begin{equation*}
 \frac{1-1/(m-1)-c}{8}=-\frac1{16m(m-1)}<0\,.
\end{equation*}
In either case the fiber of~$\A$ consists just of the axes. Hence $\A=K$.

\emph{A clique of size~$m$.}
Take such a clique~$S$ and choose~$p=q$ by~\eqref{sev:support}, with zeros outside~$S$. The perturbations of~$1/m$ have absolute value at most $\eta<1/m$ and sum to zero. Both mixtures are stationary for any choice of~$r(u)$, since all supported actions pay equally. In particular
\begin{equation*}
 p^{\mathsf T}Mq
 =1-\frac1m-\sum_{i\in S}(p_i-1/m)^2
 \ge1-\frac1m-n\eta^2,\qquad d\ge\frac1m\,.
\end{equation*}
On $w=u$ choose an orbit of least period $T=128n^2$ by Lemma~\ref{sev:clock}. The functions~$h,k$ have positive means with a common quantitative margin. Indeed,
\begin{align*}
 n^2\avg h
 &\ge\frac{n^2}{8}\left(\frac1{2m(m-1)}-n\eta^2\right)-\frac{\pi}{128}
 \ge\frac1{16}-\frac1{80000n^3}-\frac{\pi}{128}>\frac1{32}\,,\\
 n^2\avg k
 &\ge\frac{n^2}{8}\left(\frac1m-\frac1{2n}\right)-\frac{\pi}{128}
 \ge\frac n{16}-\frac{\pi}{128}>\frac1{32}\,,
\end{align*}
using $2\le m\le n$ and $\pi<22/7$.

Lemma~\ref{sev:average}(ii) already yields $\A\ne K$. For the distance bound, start the backward orbit at
\begin{equation*}
 x=y=\frac1{1024n^2}\,.
\end{equation*}
During a period each log ratio can rise by at most $\gamma T=1$, so each probability is at most $e/(1024n^2)<1/(128n^2)$ in the first period. Integrating~\eqref{sev:rev} bounds the net change of each log ratio by
\begin{equation*}
 \gamma T\left(-\frac1{32n^2}+\frac2{128n^2}\right)=-\frac1{64n^2}\,.
\end{equation*}
Both initial probabilities for the next period are smaller. Iterating, the log ratios tend to~$-\infty$ even between period endpoints. The chosen point belongs to~$\A$ by Lemma~\ref{sev:trap}, and~\eqref{haus} gives the claimed distance.

\begin{proof}[Proof of Theorem~\ref{sev:hard}]
The table and~$H$ are obtained in polynomial time. The periodic initial condition is used only to prove existence and is not part of the input. The two cases show that the complement of \clique{} reduces to $\A=K$, equivalently to minimal attraction of~$K$. The positive-distance alternative corresponds to \clique. Given one approximation to absolute error $1/(4096n^2)$, comparison with $1/(2048n^2)$ distinguishes the two cases.
\end{proof}

The observable $(b,x,y)\mapsto\min\{x,y\}$ is $1$-Lipschitz. Its maximum on any nonempty compact set~$E$ differs from~\eqref{haus} by at most $d_{\mathrm H}(E,\A)$. Thus the bound extends to representations allowing this maximum to be computed in polynomial time, including explicit finite sets of rational profiles. The scalar estimate requires no description of the attractor.

\section{Scope and finite checks}

Unless $\mathrm P=\NP$, no polynomial-time algorithm attains the accuracy in Theorem~\ref{sev:hard}, even with the entire preference graph given in advance for each~$n$.

For seven players in general, attraction is undecidable by~\cite[Corollary~1.4]{YuanSunBimatrix}. Add five independent binary players with payoffs~$0,-1$ to a bimatrix game. Each added probability of action~$1$ solves $\dot x=-x(1-x)$ and tends to zero uniformly for $x(0)\le1/2$. Thus if~$K$ attracts, so does the content $K\times\{0\}^5$ of the new sink $H\times\{0\}^5$. The converse follows by restriction to the invariant face where the five coordinates vanish. Lemma~\ref{pre:face} gives minimality whenever attraction holds.

Run \verb|python3 anc/exact_checks.py| for exact rational checks. The script tests~$210$ bimatrix games and~$273$ clique witnesses from all graphs on two to four original vertices. It checks the five-player graph by affine endpoint comparisons and every unilateral comparison in the~$18$ seven-player instances with $n=2,3$.

For $2\le n\le8$ it tests all $86\,367$ ordered pairs of nonempty supports in~\eqref{sev:coord} with $r=1$, verifying the potential separation at $1\,433$ stationary pairs and the adjacency estimate on $466$ clique supports. It also checks both sets of margins for all $4\,950$ pairs of sizes and targets from two through~$100$, using $\pi<22/7$ and $e<3$ for the periodic bounds. Only the Python standard library is needed.


\begin{thebibliography}{YS26h}
\setlength{\itemsep}{2pt}
\setlength{\parskip}{0pt}
\raggedright

\bibitem[YS26a]{YuanSunThreshold}
R.~Yuan and Z.~Sun.
A heteroclinic threshold for the replicator dynamics in four-by-four games.
Preprint, Zenodo (2026). \href{https://doi.org/10.5281/zenodo.25424814}{doi:10.5281/zenodo.25424814}.

\bibitem[YS26b]{YuanSunCertificates}
R.~Yuan and Z.~Sun.
Quantitative certificates and linear programming for replicator attractors.
Preprint, Zenodo (2026). \href{https://doi.org/10.5281/zenodo.25424914}{doi:10.5281/zenodo.25424914}.

\bibitem[YS26c]{YuanSunMergers}
R.~Yuan and Z.~Sun.
Mergers of sink equilibria and isolation in the replicator flow.
Preprint, Zenodo (2026). \href{https://doi.org/10.5281/zenodo.25426886}{doi:10.5281/zenodo.25426886}.

\bibitem[YS26d]{YuanSunSmall}
R.~Yuan and Z.~Sun.
Local sources and minimal attractors in small bimatrix games.
Preprint, Zenodo (2026). \href{https://doi.org/10.5281/zenodo.25427045}{doi:10.5281/zenodo.25427045}.

\bibitem[YS26e]{YuanSunLowRank}
R.~Yuan and Z.~Sun.
A four-cell test for replicator attraction in low-rank bimatrix games.
Preprint, Zenodo (2026). \href{https://doi.org/10.5281/zenodo.25502164}{doi:10.5281/zenodo.25502164}.

\bibitem[YS26f]{YuanSunArithmetic}
R.~Yuan and Z.~Sun.
The arithmetical complexity of attraction in multipopulation replicator flows.
Preprint, Zenodo (2026). \href{https://doi.org/10.5281/zenodo.25511715}{doi:10.5281/zenodo.25511715}.

\bibitem[YS26g]{YuanSunEntropy}
R.~Yuan and Z.~Sun.
Detecting positive entropy on minimal attractors of binary-action games.
Preprint, Zenodo (2026). \href{https://doi.org/10.5281/zenodo.25512273}{doi:10.5281/zenodo.25512273}.

\bibitem[YS26h]{YuanSunBimatrix}
R.~Yuan and Z.~Sun.
Undecidability of attraction in bimatrix replicator dynamics.
Preprint, Zenodo (2026). \href{https://doi.org/10.5281/zenodo.25527009}{doi:10.5281/zenodo.25527009}.

\bibitem[BS23]{BS}
O.~Biggar and I.~Shames.
\href{https://proceedings.mlr.press/v201/biggar23a.html}{The replicator dynamic, chain components and the response graph}.
In \emph{Proceedings of the 34th International Conference on Algorithmic Learning Theory}, PMLR \textbf{201} (2023), 237--258.

\bibitem[BP26]{BP}
O.~Biggar and C.~H.~Papadimitriou.
\href{https://proceedings.mlr.press/v313/biggar26a.html}{Sink equilibria and the attractors of learning in games}.
In \emph{Proceedings of the 37th International Conference on Algorithmic Learning Theory}, PMLR \textbf{313} (2026), 1--21.

\bibitem[Kar72]{Karp}
R.~M.~Karp.
\href{https://doi.org/10.1007/978-1-4684-2001-2_9}{Reducibility among combinatorial problems}.
In R.~E.~Miller and J.~W.~Thatcher (eds.), \emph{Complexity of Computer Computations}, Plenum Press, New York, 1972, 85--103.

\bibitem[Tes12]{Teschl}
G.~Teschl.
\href{https://www.mat.univie.ac.at/~gerald/ftp/book-ode/ode.pdf}{\emph{Ordinary Differential Equations and Dynamical Systems}}.
Graduate Studies in Mathematics \textbf{140}. American Mathematical Society, Providence, RI, 2012.

\bibitem[MS65]{MS}
T.~S.~Motzkin and E.~G.~Straus.
\href{https://doi.org/10.4153/CJM-1965-053-6}{Maxima for graphs and a new proof of a theorem of Tur\'an}.
\emph{Canadian Journal of Mathematics} \textbf{17} (1965), 533--540.

\end{thebibliography}
\end{document}